\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\HH}{\mathbb H}
\title[Why can motions be added?]{Why can motions be added?\\ A state is a body that has been moved}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
In the previous works of this series we added the motions of a body, and from the sums we obtained the dimension three, the tetrahedron and a crystal. But why should motions be added? Nobody adds two rotations of a chair. In quantum mechanics, instead, states are added every day. Here we suppose that a state is a body that has been moved. We ask that the sum of two states is a state, and that no continuous motion is invisible. We do not say in which space the motions are, but only that they respect the sums and the lengths of the states. We prove that they are the turns of a circle, or the rotations of a space with three dimensions, taken with a sign. Then the motions can be added because the states can. None of the two requests is sufficient alone. Such a state contains also a phase, that is a turn of the body around its own axis. The $24$ motions of a tetrahedron, seen as states, are the six corners of an octahedron or the four corners of a tetrahedron, according to the choice of the axis. The honest counterpart is long. The superposition principle is assumed, the rule of the probabilities is not derived, the turns of the body are not the weak force, and two particles do not satisfy the requests. For our crystal we also need that a place is a state, and this is an hypothesis with a high price.
\end{abstract}
\maketitle

\section{Introduction: the chair and the electron}
Turn a chair by a quarter of a turn around the vertical, and then put it back and turn it on its side. These are two motions. We can make one after the other, but what is their sum? The question seems to have no meaning. In \cite{C38} we gave a meaning to it. A motion is a product of mirrors, products of mirrors can be added, and the sum of two motions is again a motion, up to its size, only if the space has at most three dimensions. With three other requests we obtained the dimension three and the tetrahedron. But we wrote that we did not know \emph{why} motions should be added.

There is a place where this sum is done every day. An electron with the spin up and an electron with the spin down are two states, and their sum is a state too. It is the superposition principle. For the electron it has a surprising property, i.e., the sum of ``up'' and ``down'' is not a strange mixture, but the spin in a horizontal direction. In other words, \emph{the sum of two moved electrons is an electron that has been moved in a third way}. This is precisely the sentence ``the sum of two motions is a motion''.

In this work we ask how much of \cite{C38} follows from this remark. The answer is in the following statement, where we do not say what is the group of the motions, and we do not mention any space.
\begin{quote}\emph{Every state is one reference state that has been moved. The sum of two states is a state. No continuous motion is invisible. Then, if the motions respect the sums and the lengths, they are the turns of a circle, or the rotations of the space with three dimensions, taken with a sign.}\end{quote}
Hence, if we leave aside the circle, where all the turns commute, three dimensions are the only ones where a body can be in superposition of two positions and be, for this reason, simply in another position (Theorem \ref{thm:main}).

\emph{What was known.} All the ingredients are classical. The spheres that are also groups were studied by Samelson \cite{Sam}, and the groups that move a sphere transitively by Montgomery and Samelson \cite{MS} and by Borel \cite{Bor}. For an expert our theorem is a corollary of these works, and we give a proof of one page because it is elementary. Its last step is the one of the theorem of Frobenius \cite{Fro}. If the size is considered as a part of the motion, there is exactly one motion between any two vectors different from zero. Continuous groups of linear maps of this type are equivalent to the near-fields over the real numbers, that were classified by Kalscheuer \cite{Kal}. There a change of the size can be accompanied by a turn, and some twisted cases appear. That a spinor is a rotation with a size, and that the imaginary unit of the electron generates a rotation in a plane related to the spin, is the point of view of Hestenes \cite{Hes}. The three kinds of quantum mechanics, with real numbers, complex numbers and quaternions, are discussed by Baez \cite{Bae}, where the spin one half is quaternionic. In the reconstructions of the quantum theory a continuous reversible motion between any two pure states is an axiom, e.g., in Hardy \cite{Har} and in Daki\'c and Brukner \cite{DB2}, and M\"uller and Masanes \cite{MM}, and again Daki\'c and Brukner \cite{DB}, connect the dimension of space with the smallest quantum system. These works derive much more than we do, and from probabilities. The idea that the group $SU(2)$ of the simplest quantum alternative is the reason of the three dimensions is older, and it is of von Weizs\"acker. He also proposed the sphere $S^3$ of this group as a model of the space of the cosmos, see the review of Lyre \cite{Lyr}. We use only the sum.

\emph{What we add.} We add the reading of the request (a) of \cite{C38} as the superposition principle, with the hypothesis that makes it true, the list of what this reading gives and does not give, and the exact description of the states that are points of the crystal. We did not find these statements in this form, but our search was short.

In Sec.~2 we prove the theorem. In Sec.~3 we look at the phase and at the probabilities. Sec.~4 is about the turns of the body, and Sec.~5 about the states of the tetrahedron. In Sec.~6 we see where the idea stops, i.e., at two particles, and Sec.~7 contains the accounts.

\section{A state is a body that has been moved}
\subsection{The requests} Let $V$ be a real vector space of finite dimension $d$ with a scalar product. We take $d\geq2$, because for $d=1$ there is nothing to move. A complex vector is a particular case, because $\CC^N$ is $\RR^{2N}$. Let $G$ be a closed and connected group of rotations of $V$. We call its elements \emph{motions}, and we do not suppose that they are the motions of some space. Let $\psi_0$ be a vector of length one, i.e., the body in its reference position. The \emph{states} are the vectors $\lambda\,g\psi_0$, where $g$ is a motion and the real number $\lambda$ is a size, and we take $V$ as the space that they generate. We ask two things.
\begin{itemize}
\item[(S)] \emph{Superposition.} The sum of two states is a state.
\item[(I)] \emph{No invisible motion.} If a continuous group of motions, with one parameter, leaves $\psi_0$ where it is, then it is trivial.
\end{itemize}
A part of the quantum theory is already in the words that we use, i.e., the states are vectors, and a motion respects their sums and their lengths. What (S) adds is that no vector is missing. The sums of the states fill $V$ by definition, and (S) says that each of them is again a moved body, i.e., that the motions and the sizes reach all the vectors of $V$. The length is important too. If a motion could change it, also the motions along a logarithmic spiral of the plane would satisfy the two requests. The second request is about the body. A bottle that turns around its axis does not change its position, and we could not say, from the position, if it has been turned. The request (I) says that our body is not a bottle, i.e., the state shows all the motion.

\begin{thm}[superposition of positions]\label{thm:main}
Suppose \textup{(S)} and \textup{(I)}. Then $d=2$ or $d=4$, and in a suitable basis
\begin{itemize}
\item[] $V=\CC$, and $G$ is the group of the complex numbers of length one, or
\item[] $V=\HH$, i.e., the quaternions, and $G$ is the group of the unit quaternions, that act from the left.
\end{itemize}
Every state of length one is reached by exactly one motion, and the sum of two motions is a real multiple of a motion. Conversely, in the two cases \textup{(S)} and \textup{(I)} are true.
\end{thm}
\begin{proof}
\emph{Each state is reached.} By (S) the states are a vector space, hence they are all $V$. Then a vector of length one is $g\psi_0$ or $-g\psi_0$. The sets $G\psi_0$ and $-G\psi_0$ are closed, and they are equal or disjoint. Since the sphere is connected, they are equal, and $G\psi_0$ is the sphere $S^{d-1}$.

\emph{Only once.} The motions that fix $\psi_0$ are a closed group without continuous parts, i.e., a finite group. Hence $G$ covers the sphere a finite number of times. If $d\geq3$ the sphere has no connected covering with more than one sheet, and if $d=2$ the group is the one of all the rotations of the plane. In both cases only the motion $1$ fixes $\psi_0$. The same holds for each other state $g\psi_0$, hence \emph{a motion different from $1$ does not fix any state}.

\emph{The slow motions.} Let $\mathfrak g$ be the space of the generators, i.e., of the antisymmetric matrices $X$ with $e^{tX}\in G$ for all $t$. If $X\neq0$, then $V$ is a sum of orthogonal planes, where $e^{tX}$ is a turn with a frequency $\mu>0$. There is no vector with $\mu=0$, because it would be fixed. At the time $2\pi/\mu$ the vectors of one plane return to their place, hence $e^{2\pi X/\mu}=1$, and all the other frequencies are integer multiples of $\mu$. This is true for each frequency, hence they are all equal, and $X^2=-\mu^2$. We write $|X|$ for $\mu$. The square of $X+Y$ is a number too, therefore $XY+YX$ is a number $-2\langle X,Y\rangle$, and we have a scalar product on $\mathfrak g$. By the previous step $X\mapsto X\psi_0$ is a bijection from $\mathfrak g$ to the vectors orthogonal to $\psi_0$, hence $\dim\mathfrak g=d-1$.

\emph{There is place for one or for three.} If $\dim\mathfrak g=1$, the numbers $x+yX$ are $\CC$. Otherwise let $X,Y$ be in $\mathfrak g$, orthogonal and with $|X|=|Y|=1$. They anticommute, and $Z=XY=\frac12(XY-YX)$ is in $\mathfrak g$, because the commutator of two generators is a generator. Moreover $Z^2=-1$, and $Z$ anticommutes with $X$ and with $Y$, hence it is orthogonal to them, and two dimensions are not sufficient. Suppose that there is a fourth $W\neq0$ orthogonal to $X,Y,Z$. Then $W$ anticommutes with $X$ and with $Y$, hence it \emph{commutes} with $Z=XY$. But it must also anticommute with $Z$, thus $WZ=0$, and this is impossible because $Z^2=-1$. Therefore $\mathfrak g$ has the basis $X,Y,Z$, with the rules of $i,j,k$, and the sums $x_0+x_1X+x_2Y+x_3Z$ are the quaternions. The map $q\mapsto q\psi_0$ identifies them with $V$.

\emph{The end.} In a connected closed group of rotations each motion is $e^X$ for some $X$ in $\mathfrak g$, and $e^X=\cos|X|+\sin|X|\,\frac{X}{|X|}$. These are all the numbers of length one of $\CC$ or of $\HH$. A sum of them is a number of $\CC$ or of $\HH$, i.e., a multiple of a number of length one. The converse is immediate.
\end{proof}

The heart of the proof is the letter $W$, as in the theorem of Frobenius \cite{Fro}. \emph{Two independent turns give a third one, and for a fourth there is no place.} It is the same reason for which in \cite{C38} four mirrors destroy the sum.

\subsection{Where is the space?} We did not put a space in the hypotheses, but there is one in the conclusions. If the motions do not all commute we are in the case of $\HH$. Then the slow motions are a space with three dimensions, where a motion $g$ acts by $X\mapsto gX\tilde g$, and these are all the rotations of $\RR^3$. The two motions $\pm g$ give the same rotation, and $-1$ is a complete turn.

If we prefer to start from a space, we can take as motions the rotations of $\RR^n$, with sign, in any representation where no turn is forgotten. They have $\frac12n(n-1)$ parameters, and by the theorem this number must be $1$ or $3$. \emph{Hence $n=2$ or $n=3$}, and the bound of \cite{C38} is found again by counting. We can also join the two works.

\begin{cor}[the body]\label{cor:body}
Suppose \textup{(S)} and \textup{(I)}, and that the motions do not all commute. Let $\Gamma$ be a group of motions, such that the sums of its elements form a crystal, i.e., a discrete set, and such that no line of the space of the slow motions is sent into itself by all of $\Gamma$. Then $\Gamma$ is the group of the $24$ motions of a tetrahedron, and the crystal is the ring $\mathcal H$ of Hurwitz, up to the choice of the axes.
\end{cor}
\begin{proof}
By the theorem $\Gamma$ is a group of unit quaternions, and the sums are multiples of motions. In $\RR^3$ a group without an invariant line is not commutative. These are the hypotheses (a), (b), (c) and (d) of the main theorem of \cite{C38}.
\end{proof}

We recall that $\mathcal H$ is made of the quaternions whose components are all integers, or all integers plus $\frac12$. In \cite{C38} the request (a) was ``the sum of two motions is a motion''. Now it is a consequence of (S) and (I). \emph{We did not remove an assumption, we exchanged it with a better known one.}

\subsection{Which request does the work?} In Table \ref{tab:gr} we collect some groups. The request (S) alone is satisfied by many of them. For instance, the arrows of $\RR^n$ can be added in every dimension $n$, and an arrow that has been turned is an arrow. But the turns around the arrow are invisible as soon as $n\geq3$. The complete list of the groups that move all the unit vectors into each other is known \cite{MS,Bor}, and it contains also the spinors of dimension seven and nine. \emph{Hence (S) alone does not select the dimension three.} Also (I) alone does not. For instance, a general state of a particle with spin $\frac32$ shows all the rotations of $\RR^3$. But the rotations have three parameters and the states of length one have seven, hence the sum of two moved states is not always a moved state. The two requests work only together.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lcccc@{}}
\toprule
motions, and what they move & $d$ & invisible motions & (S) & (I)\\
\midrule
turns of a circle, on $\CC$ & $2$ & $0$ & yes & yes\\
\textbf{rotations of $\RR^3$ with sign, on the spinors} $\CC^2=\HH$ & $4$ & $0$ & \textbf{yes} & \textbf{yes}\\\addlinespace
rotations of $\RR^3$, on the arrows & $3$ & $1$ & yes & no\\
rotations of $\RR^n$, on the arrows & $n$ & $\frac12(n-1)(n-2)$ & yes & no\\
$SU(3)$ on $\CC^3$ & $6$ & $3$ & yes & no\\
rotations of $\RR^7$ with sign, on the spinors & $8$ & $14$ & yes & no\\
rotations of $\RR^9$ with sign, on the spinors & $16$ & $21$ & yes & no\\\addlinespace
rotations of $\RR^3$ with sign, on the states of spin $\frac32$ & $8$ & $0$ & no & yes\\
rotations of $\RR^{10}$ with sign, on the spinors of one hand & $32$ & $15$ & no & no\\
two particles with spin $\frac12$, moved separately & $8$ & $1$ & no & no\\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{\emph{Some groups of motions. The third column is the number of parameters of the motions that do not change a state, for $n\geq3$ in the fourth line. In the last three lines the state is a general one, and in the last one also the phase is a motion.}}\label{tab:gr}
\end{table}

Is (I) natural, or is it put in by us? We must say both. It is natural if a state \emph{is} the position of a body, because a position that does not show a motion is not a complete position. But the quantum theory does not ask it. A particle with three states, e.g., a spin one, satisfies the superposition principle, but the rotations of space are too few to reach all its states, and each group that reaches all of them contains invisible motions. So (I) is a property of the smallest spin, and we take it as a property of the world. This is our main assumption.

\section{The axis, the phase and the probabilities}
\subsection{Why there is a phase} In the books a state of the spin is a ray of $\CC^2$, i.e., a vector up to a complex number, and the rays are the directions of $\RR^3$. Could each \emph{ray} be reached by exactly one motion?

\begin{prop}[the phase is necessary]\label{prop:pha}
For $N\geq2$ no connected and closed group of motions reaches each ray of $\CC^N$ exactly once.
\end{prop}
\begin{proof}
If it did, the space of the rays would be a group with continuous parameters. On such a group there is a field of arrows that is never zero, i.e., we take an arrow in one point and we move it everywhere. Hence its Euler characteristic is zero. But the space of the rays of $\CC^N$ has characteristic $N$.
\end{proof}
For $N=2$ it is the well-known fact that a hairy ball cannot be combed. In simple words, \emph{the directions of space are not a group, hence a state that remembers its motion must be more than a direction}. What is the rest? We write $\psi=\lambda g$ in $\HH$, and we choose an axis in the body, e.g., $k$. After the motion the axis points to
\begin{equation}\label{axis} r=g\,k\,\tilde g . \end{equation}
If before the motion we turn the body around its axis, i.e., if we replace $g$ by $g\,e^{\alpha k}$, then $r$ does not change. This is the phase. The multiplication by the imaginary unit is $\psi\mapsto\psi k$, and it is a half turn of the body around its own axis. The phase $e^{\alpha k}$ is a turn of $2\alpha$, therefore a complete turn is $-1$. This sign was seen in 1975 with neutrons, i.e., if a wave is divided in two parts and only one of them makes a complete turn, the interference is inverted, and it returns as before only after two complete turns \cite{Rau,Wer}. Our reading of the phase is near to the one of Hestenes \cite{Hes}. We do not derive that nature chooses an axis. We only say that if we want a phase that commutes with all the motions, we must choose a unit $k$ on the right, and that all the choices are equivalent.

\begin{figure}[t]
\centering
\resizebox{.86\textwidth}{!}{\begin{tikzpicture}\shade[ball color=blue!10,opacity=.45] (0.000,0.000) circle(1.150);\draw[gray!60] (0.000,0.000) circle(1.150);\draw[gray!65,line width=.35pt] (-0.468,-0.307)--(-0.374,-0.318);\draw[gray!65,line width=.35pt] (-0.374,-0.318)--(-0.278,-0.326);\draw[gray!65,line width=.35pt] (-0.278,-0.326)--(-0.180,-0.332);\draw[gray!65,line width=.35pt] (-0.180,-0.332)--(-0.080,-0.335);\draw[gray!65,line width=.35pt] (-0.080,-0.335)--(0.020,-0.336);\draw[gray!65,line width=.35pt] (0.020,-0.336)--(0.120,-0.334);\draw[gray!65,line width=.35pt] (0.120,-0.334)--(0.219,-0.330);\draw[gray!65,line width=.35pt] (0.219,-0.330)--(0.317,-0.323);\draw[gray!65,line width=.35pt] (0.317,-0.323)--(0.412,-0.314);\draw[gray!65,line width=.35pt] (0.412,-0.314)--(0.504,-0.302);\draw[gray!65,line width=.35pt] (0.504,-0.302)--(0.592,-0.288);\draw[gray!65,line width=.35pt] (0.592,-0.288)--(0.676,-0.272);\draw[gray!65,line width=.35pt] (0.676,-0.272)--(0.754,-0.254);\draw[gray!65,line width=.35pt] (0.754,-0.254)--(0.827,-0.234);\draw[gray!65,line width=.35pt] (0.827,-0.234)--(0.894,-0.212);\draw[gray!65,line width=.35pt] (0.894,-0.212)--(0.953,-0.188);\draw[gray!65,line width=.35pt] (0.953,-0.188)--(1.006,-0.163);\draw[gray!65,line width=.35pt] (1.006,-0.163)--(1.051,-0.137);\draw[gray!65,line width=.35pt] (1.051,-0.137)--(1.087,-0.109);\draw[gray!65,line width=.35pt] (1.087,-0.109)--(1.116,-0.081);\draw[gray!65,line width=.35pt] (1.116,-0.081)--(1.136,-0.053);\draw[gray!65,line width=.35pt] (1.136,-0.053)--(1.147,-0.023);\draw[gray!65,line width=.35pt] (1.147,-0.023)--(1.150,0.006);\draw[gray!28,line width=.35pt] (1.150,0.006)--(1.144,0.035);\draw[gray!28,line width=.35pt] (1.144,0.035)--(1.129,0.064);\draw[gray!28,line width=.35pt] (1.129,0.064)--(1.105,0.093);\draw[gray!28,line width=.35pt] (1.105,0.093)--(1.074,0.120);\draw[gray!28,line width=.35pt] (1.074,0.120)--(1.034,0.147);\draw[gray!28,line width=.35pt] (1.034,0.147)--(0.986,0.173);\draw[gray!28,line width=.35pt] (0.986,0.173)--(0.930,0.198);\draw[gray!28,line width=.35pt] (0.930,0.198)--(0.868,0.221);\draw[gray!28,line width=.35pt] (0.868,0.221)--(0.799,0.242);\draw[gray!28,line width=.35pt] (0.799,0.242)--(0.724,0.261);\draw[gray!28,line width=.35pt] (0.724,0.261)--(0.643,0.279);\draw[gray!28,line width=.35pt] (0.643,0.279)--(0.558,0.294);\draw[gray!28,line width=.35pt] (0.558,0.294)--(0.468,0.307);\draw[gray!28,line width=.35pt] (0.468,0.307)--(0.374,0.318);\draw[gray!28,line width=.35pt] (0.374,0.318)--(0.278,0.326);\draw[gray!28,line width=.35pt] (0.278,0.326)--(0.180,0.332);\draw[gray!28,line width=.35pt] (0.180,0.332)--(0.080,0.335);\draw[gray!28,line width=.35pt] (0.080,0.335)--(-0.020,0.336);\draw[gray!28,line width=.35pt] (-0.020,0.336)--(-0.120,0.334);\draw[gray!28,line width=.35pt] (-0.120,0.334)--(-0.219,0.330);\draw[gray!28,line width=.35pt] (-0.219,0.330)--(-0.317,0.323);\draw[gray!28,line width=.35pt] (-0.317,0.323)--(-0.412,0.314);\draw[gray!28,line width=.35pt] (-0.412,0.314)--(-0.504,0.302);\draw[gray!28,line width=.35pt] (-0.504,0.302)--(-0.592,0.288);\draw[gray!28,line width=.35pt] (-0.592,0.288)--(-0.676,0.272);\draw[gray!28,line width=.35pt] (-0.676,0.272)--(-0.754,0.254);\draw[gray!28,line width=.35pt] (-0.754,0.254)--(-0.827,0.234);\draw[gray!28,line width=.35pt] (-0.827,0.234)--(-0.894,0.212);\draw[gray!28,line width=.35pt] (-0.894,0.212)--(-0.953,0.188);\draw[gray!28,line width=.35pt] (-0.953,0.188)--(-1.006,0.163);\draw[gray!28,line width=.35pt] (-1.006,0.163)--(-1.051,0.137);\draw[gray!28,line width=.35pt] (-1.051,0.137)--(-1.087,0.109);\draw[gray!28,line width=.35pt] (-1.087,0.109)--(-1.116,0.081);\draw[gray!28,line width=.35pt] (-1.116,0.081)--(-1.136,0.053);\draw[gray!28,line width=.35pt] (-1.136,0.053)--(-1.147,0.023);\draw[gray!28,line width=.35pt] (-1.147,0.023)--(-1.150,-0.006);\draw[gray!65,line width=.35pt] (-1.150,-0.006)--(-1.144,-0.035);\draw[gray!65,line width=.35pt] (-1.144,-0.035)--(-1.129,-0.064);\draw[gray!65,line width=.35pt] (-1.129,-0.064)--(-1.105,-0.093);\draw[gray!65,line width=.35pt] (-1.105,-0.093)--(-1.074,-0.120);\draw[gray!65,line width=.35pt] (-1.074,-0.120)--(-1.034,-0.147);\draw[gray!65,line width=.35pt] (-1.034,-0.147)--(-0.986,-0.173);\draw[gray!65,line width=.35pt] (-0.986,-0.173)--(-0.930,-0.198);\draw[gray!65,line width=.35pt] (-0.930,-0.198)--(-0.868,-0.221);\draw[gray!65,line width=.35pt] (-0.868,-0.221)--(-0.799,-0.242);\draw[gray!65,line width=.35pt] (-0.799,-0.242)--(-0.724,-0.261);\draw[gray!65,line width=.35pt] (-0.724,-0.261)--(-0.643,-0.279);\draw[gray!65,line width=.35pt] (-0.643,-0.279)--(-0.558,-0.294);\draw[gray!65,line width=.35pt] (-0.558,-0.294)--(-0.468,-0.307);\draw[->,>=stealth,line width=1.5pt,blue!70!black] (0.000,0.000)--(0.414,0.652);\fill[red!75!black] (0.385,0.607)--(0.207,0.326)--(0.830,0.337)--cycle;\draw[->,>=stealth,orange!85!black,line width=1pt] (0.365,0.196)--(0.343,0.231)--(0.316,0.265)--(0.285,0.296)--(0.250,0.325)--(0.213,0.350)--(0.174,0.372)--(0.133,0.389)--(0.091,0.402)--(0.049,0.411)--(0.007,0.414)--(-0.033,0.413)--(-0.071,0.407)--(-0.107,0.396)--(-0.139,0.381)--(-0.168,0.361)--(-0.192,0.338)--(-0.211,0.311)--(-0.226,0.281)--(-0.235,0.248)--(-0.239,0.213)--(-0.237,0.177)--(-0.230,0.140)--(-0.218,0.103)--(-0.200,0.066)--(-0.178,0.031)--(-0.151,-0.003)--(-0.120,-0.035)--(-0.086,-0.064)--(-0.049,-0.089)--(-0.009,-0.111)--(0.032,-0.128)--(0.074,-0.141)--(0.116,-0.150)--(0.157,-0.154)--(0.197,-0.152)--(0.236,-0.146)--(0.271,-0.136)--(0.304,-0.120)--(0.332,-0.101);\shade[ball color=blue!10,opacity=.45] (4.300,0.000) circle(1.150);\draw[gray!60] (4.300,0.000) circle(1.150);\draw[gray!65,line width=.35pt] (3.832,-0.307)--(3.926,-0.318);\draw[gray!65,line width=.35pt] (3.926,-0.318)--(4.022,-0.326);\draw[gray!65,line width=.35pt] (4.022,-0.326)--(4.120,-0.332);\draw[gray!65,line width=.35pt] (4.120,-0.332)--(4.220,-0.335);\draw[gray!65,line width=.35pt] (4.220,-0.335)--(4.320,-0.336);\draw[gray!65,line width=.35pt] (4.320,-0.336)--(4.420,-0.334);\draw[gray!65,line width=.35pt] (4.420,-0.334)--(4.519,-0.330);\draw[gray!65,line width=.35pt] (4.519,-0.330)--(4.617,-0.323);\draw[gray!65,line width=.35pt] (4.617,-0.323)--(4.712,-0.314);\draw[gray!65,line width=.35pt] (4.712,-0.314)--(4.804,-0.302);\draw[gray!65,line width=.35pt] (4.804,-0.302)--(4.892,-0.288);\draw[gray!65,line width=.35pt] (4.892,-0.288)--(4.976,-0.272);\draw[gray!65,line width=.35pt] (4.976,-0.272)--(5.054,-0.254);\draw[gray!65,line width=.35pt] (5.054,-0.254)--(5.127,-0.234);\draw[gray!65,line width=.35pt] (5.127,-0.234)--(5.194,-0.212);\draw[gray!65,line width=.35pt] (5.194,-0.212)--(5.253,-0.188);\draw[gray!65,line width=.35pt] (5.253,-0.188)--(5.306,-0.163);\draw[gray!65,line width=.35pt] (5.306,-0.163)--(5.351,-0.137);\draw[gray!65,line width=.35pt] (5.351,-0.137)--(5.387,-0.109);\draw[gray!65,line width=.35pt] (5.387,-0.109)--(5.416,-0.081);\draw[gray!65,line width=.35pt] (5.416,-0.081)--(5.436,-0.053);\draw[gray!65,line width=.35pt] (5.436,-0.053)--(5.447,-0.023);\draw[gray!65,line width=.35pt] (5.447,-0.023)--(5.450,0.006);\draw[gray!28,line width=.35pt] (5.450,0.006)--(5.444,0.035);\draw[gray!28,line width=.35pt] (5.444,0.035)--(5.429,0.064);\draw[gray!28,line width=.35pt] (5.429,0.064)--(5.405,0.093);\draw[gray!28,line width=.35pt] (5.405,0.093)--(5.374,0.120);\draw[gray!28,line width=.35pt] (5.374,0.120)--(5.334,0.147);\draw[gray!28,line width=.35pt] (5.334,0.147)--(5.286,0.173);\draw[gray!28,line width=.35pt] (5.286,0.173)--(5.230,0.198);\draw[gray!28,line width=.35pt] (5.230,0.198)--(5.168,0.221);\draw[gray!28,line width=.35pt] (5.168,0.221)--(5.099,0.242);\draw[gray!28,line width=.35pt] (5.099,0.242)--(5.024,0.261);\draw[gray!28,line width=.35pt] (5.024,0.261)--(4.943,0.279);\draw[gray!28,line width=.35pt] (4.943,0.279)--(4.858,0.294);\draw[gray!28,line width=.35pt] (4.858,0.294)--(4.768,0.307);\draw[gray!28,line width=.35pt] (4.768,0.307)--(4.674,0.318);\draw[gray!28,line width=.35pt] (4.674,0.318)--(4.578,0.326);\draw[gray!28,line width=.35pt] (4.578,0.326)--(4.480,0.332);\draw[gray!28,line width=.35pt] (4.480,0.332)--(4.380,0.335);\draw[gray!28,line width=.35pt] (4.380,0.335)--(4.280,0.336);\draw[gray!28,line width=.35pt] (4.280,0.336)--(4.180,0.334);\draw[gray!28,line width=.35pt] (4.180,0.334)--(4.081,0.330);\draw[gray!28,line width=.35pt] (4.081,0.330)--(3.983,0.323);\draw[gray!28,line width=.35pt] (3.983,0.323)--(3.888,0.314);\draw[gray!28,line width=.35pt] (3.888,0.314)--(3.796,0.302);\draw[gray!28,line width=.35pt] (3.796,0.302)--(3.708,0.288);\draw[gray!28,line width=.35pt] (3.708,0.288)--(3.624,0.272);\draw[gray!28,line width=.35pt] (3.624,0.272)--(3.546,0.254);\draw[gray!28,line width=.35pt] (3.546,0.254)--(3.473,0.234);\draw[gray!28,line width=.35pt] (3.473,0.234)--(3.406,0.212);\draw[gray!28,line width=.35pt] (3.406,0.212)--(3.347,0.188);\draw[gray!28,line width=.35pt] (3.347,0.188)--(3.294,0.163);\draw[gray!28,line width=.35pt] (3.294,0.163)--(3.249,0.137);\draw[gray!28,line width=.35pt] (3.249,0.137)--(3.213,0.109);\draw[gray!28,line width=.35pt] (3.213,0.109)--(3.184,0.081);\draw[gray!28,line width=.35pt] (3.184,0.081)--(3.164,0.053);\draw[gray!28,line width=.35pt] (3.164,0.053)--(3.153,0.023);\draw[gray!28,line width=.35pt] (3.153,0.023)--(3.150,-0.006);\draw[gray!65,line width=.35pt] (3.150,-0.006)--(3.156,-0.035);\draw[gray!65,line width=.35pt] (3.156,-0.035)--(3.171,-0.064);\draw[gray!65,line width=.35pt] (3.171,-0.064)--(3.195,-0.093);\draw[gray!65,line width=.35pt] (3.195,-0.093)--(3.226,-0.120);\draw[gray!65,line width=.35pt] (3.226,-0.120)--(3.266,-0.147);\draw[gray!65,line width=.35pt] (3.266,-0.147)--(3.314,-0.173);\draw[gray!65,line width=.35pt] (3.314,-0.173)--(3.370,-0.198);\draw[gray!65,line width=.35pt] (3.370,-0.198)--(3.432,-0.221);\draw[gray!65,line width=.35pt] (3.432,-0.221)--(3.501,-0.242);\draw[gray!65,line width=.35pt] (3.501,-0.242)--(3.576,-0.261);\draw[gray!65,line width=.35pt] (3.576,-0.261)--(3.657,-0.279);\draw[gray!65,line width=.35pt] (3.657,-0.279)--(3.742,-0.294);\draw[gray!65,line width=.35pt] (3.742,-0.294)--(3.832,-0.307);\draw[->,>=stealth,line width=1.5pt,blue!70!black] (4.300,0.000)--(4.714,0.652);\shade[ball color=blue!10,opacity=.45] (8.600,0.000) circle(1.150);\draw[gray!60] (8.600,0.000) circle(1.150);\draw[gray!65,line width=.35pt] (8.132,-0.307)--(8.226,-0.318);\draw[gray!65,line width=.35pt] (8.226,-0.318)--(8.322,-0.326);\draw[gray!65,line width=.35pt] (8.322,-0.326)--(8.420,-0.332);\draw[gray!65,line width=.35pt] (8.420,-0.332)--(8.520,-0.335);\draw[gray!65,line width=.35pt] (8.520,-0.335)--(8.620,-0.336);\draw[gray!65,line width=.35pt] (8.620,-0.336)--(8.720,-0.334);\draw[gray!65,line width=.35pt] (8.720,-0.334)--(8.819,-0.330);\draw[gray!65,line width=.35pt] (8.819,-0.330)--(8.917,-0.323);\draw[gray!65,line width=.35pt] (8.917,-0.323)--(9.012,-0.314);\draw[gray!65,line width=.35pt] (9.012,-0.314)--(9.104,-0.302);\draw[gray!65,line width=.35pt] (9.104,-0.302)--(9.192,-0.288);\draw[gray!65,line width=.35pt] (9.192,-0.288)--(9.276,-0.272);\draw[gray!65,line width=.35pt] (9.276,-0.272)--(9.354,-0.254);\draw[gray!65,line width=.35pt] (9.354,-0.254)--(9.427,-0.234);\draw[gray!65,line width=.35pt] (9.427,-0.234)--(9.494,-0.212);\draw[gray!65,line width=.35pt] (9.494,-0.212)--(9.553,-0.188);\draw[gray!65,line width=.35pt] (9.553,-0.188)--(9.606,-0.163);\draw[gray!65,line width=.35pt] (9.606,-0.163)--(9.651,-0.137);\draw[gray!65,line width=.35pt] (9.651,-0.137)--(9.687,-0.109);\draw[gray!65,line width=.35pt] (9.687,-0.109)--(9.716,-0.081);\draw[gray!65,line width=.35pt] (9.716,-0.081)--(9.736,-0.053);\draw[gray!65,line width=.35pt] (9.736,-0.053)--(9.747,-0.023);\draw[gray!65,line width=.35pt] (9.747,-0.023)--(9.750,0.006);\draw[gray!28,line width=.35pt] (9.750,0.006)--(9.744,0.035);\draw[gray!28,line width=.35pt] (9.744,0.035)--(9.729,0.064);\draw[gray!28,line width=.35pt] (9.729,0.064)--(9.705,0.093);\draw[gray!28,line width=.35pt] (9.705,0.093)--(9.674,0.120);\draw[gray!28,line width=.35pt] (9.674,0.120)--(9.634,0.147);\draw[gray!28,line width=.35pt] (9.634,0.147)--(9.586,0.173);\draw[gray!28,line width=.35pt] (9.586,0.173)--(9.530,0.198);\draw[gray!28,line width=.35pt] (9.530,0.198)--(9.468,0.221);\draw[gray!28,line width=.35pt] (9.468,0.221)--(9.399,0.242);\draw[gray!28,line width=.35pt] (9.399,0.242)--(9.324,0.261);\draw[gray!28,line width=.35pt] (9.324,0.261)--(9.243,0.279);\draw[gray!28,line width=.35pt] (9.243,0.279)--(9.158,0.294);\draw[gray!28,line width=.35pt] (9.158,0.294)--(9.068,0.307);\draw[gray!28,line width=.35pt] (9.068,0.307)--(8.974,0.318);\draw[gray!28,line width=.35pt] (8.974,0.318)--(8.878,0.326);\draw[gray!28,line width=.35pt] (8.878,0.326)--(8.780,0.332);\draw[gray!28,line width=.35pt] (8.780,0.332)--(8.680,0.335);\draw[gray!28,line width=.35pt] (8.680,0.335)--(8.580,0.336);\draw[gray!28,line width=.35pt] (8.580,0.336)--(8.480,0.334);\draw[gray!28,line width=.35pt] (8.480,0.334)--(8.381,0.330);\draw[gray!28,line width=.35pt] (8.381,0.330)--(8.283,0.323);\draw[gray!28,line width=.35pt] (8.283,0.323)--(8.188,0.314);\draw[gray!28,line width=.35pt] (8.188,0.314)--(8.096,0.302);\draw[gray!28,line width=.35pt] (8.096,0.302)--(8.008,0.288);\draw[gray!28,line width=.35pt] (8.008,0.288)--(7.924,0.272);\draw[gray!28,line width=.35pt] (7.924,0.272)--(7.846,0.254);\draw[gray!28,line width=.35pt] (7.846,0.254)--(7.773,0.234);\draw[gray!28,line width=.35pt] (7.773,0.234)--(7.706,0.212);\draw[gray!28,line width=.35pt] (7.706,0.212)--(7.647,0.188);\draw[gray!28,line width=.35pt] (7.647,0.188)--(7.594,0.163);\draw[gray!28,line width=.35pt] (7.594,0.163)--(7.549,0.137);\draw[gray!28,line width=.35pt] (7.549,0.137)--(7.513,0.109);\draw[gray!28,line width=.35pt] (7.513,0.109)--(7.484,0.081);\draw[gray!28,line width=.35pt] (7.484,0.081)--(7.464,0.053);\draw[gray!28,line width=.35pt] (7.464,0.053)--(7.453,0.023);\draw[gray!28,line width=.35pt] (7.453,0.023)--(7.450,-0.006);\draw[gray!65,line width=.35pt] (7.450,-0.006)--(7.456,-0.035);\draw[gray!65,line width=.35pt] (7.456,-0.035)--(7.471,-0.064);\draw[gray!65,line width=.35pt] (7.471,-0.064)--(7.495,-0.093);\draw[gray!65,line width=.35pt] (7.495,-0.093)--(7.526,-0.120);\draw[gray!65,line width=.35pt] (7.526,-0.120)--(7.566,-0.147);\draw[gray!65,line width=.35pt] (7.566,-0.147)--(7.614,-0.173);\draw[gray!65,line width=.35pt] (7.614,-0.173)--(7.670,-0.198);\draw[gray!65,line width=.35pt] (7.670,-0.198)--(7.732,-0.221);\draw[gray!65,line width=.35pt] (7.732,-0.221)--(7.801,-0.242);\draw[gray!65,line width=.35pt] (7.801,-0.242)--(7.876,-0.261);\draw[gray!65,line width=.35pt] (7.876,-0.261)--(7.957,-0.279);\draw[gray!65,line width=.35pt] (7.957,-0.279)--(8.042,-0.294);\draw[gray!65,line width=.35pt] (8.042,-0.294)--(8.132,-0.307);\fill (8.600,0.000) circle(.05);\node[align=center,font=\footnotesize] at (0.00,-1.65) {\textbf{real sums}\\a pole with its flag};\node[align=center,font=\footnotesize] at (4.30,-1.65) {\textbf{complex sums}\\the pole without the flag};\node[align=center,font=\footnotesize] at (8.60,-1.65) {\textbf{quaternionic sums}\\nothing};\end{tikzpicture}}
\caption{\emph{What remains of the position of a body if we identify the states that differ by a real, complex or quaternionic number on the right. The flag shows the turn around the pole, i.e., the phase.}}\label{fig:pole}
\end{figure}

\subsection{Three kinds of superposition} The same vectors of $\RR^4$ can be used with three kinds of numbers on the right. We compare a state $\psi$ with a state $\varphi$, both of length one, and we take the square $p$ of the projection of $\varphi$ on the line of $\psi$, i.e., on the vectors $\psi x$, where $x$ is a real number, a complex number $a+bk$ or a quaternion.

\begin{prop}[pole and flag]\label{prop:three}
Let $\theta$ be the angle of the rotation that brings the first body to the second one, and let $\beta$ be the angle between their axes. Then
\begin{equation}\label{p} p_\RR=\cos^2\tfrac\theta2 ,\qquad p_\CC=\cos^2\tfrac\beta2 ,\qquad p_\HH=1 . \end{equation}
\end{prop}
\begin{proof}
Let $f=\tilde\psi\varphi=\cos\frac\theta2+\sin\frac\theta2\,n$, where $n$ is a unit vector. The projection on the real line is the real part of $f$. The one on the complex line is the part of $f$ in $1$ and $k$, and its square is $\cos^2\frac\theta2+n_k^2\sin^2\frac\theta2$. The component of $fk\tilde f$ along $k$ is $\cos\beta=\cos^2\frac\theta2+(2n_k^2-1)\sin^2\frac\theta2$, hence the square is $\frac12(1+\cos\beta)$. The line of the quaternions is all the space.
\end{proof}

Thus the real numbers forget only the sign, and the state is the complete position of the body. The complex numbers forget also the turn around the axis, and the state is a direction. The quaternions forget everything, and there is only one state (Fig.~\ref{fig:pole}). The spin of the electron is the case in the middle. \emph{That nature chooses the case in the middle is not explained by one body.} In \cite{C40} we see a reason with two bodies, i.e., if they are independent and have one phase that the motions do not see, the numbers are complex.

\subsection{Is the rule of Born derived?} No. The formula \eqref{p} is the theorem of Pythagoras. That $p$ is the \emph{probability} to find $\varphi$ in the state $\psi$ is the rule of Born, and nothing in (S) and (I) speaks of probabilities. The two are compatible, because for two opposite axes the sum of the two numbers is $1$. Can we do better? The theorem of Gleason \cite{Gle} says that, if a probability is given to each line of a space of dimension at least three, such that the sum is $1$ on each orthogonal frame, then it is the square rule, possibly averaged. The complex space of the spin has dimension two, and the theorem does not apply. The real space $\HH$ has dimension four, and it applies. An orthogonal frame is given by a body and by its half turns around three orthogonal axes, e.g., by $1,i,j,k$. Then we need a measurement that distinguishes four positions, but for a spin only two outcomes are seen, i.e., $1$ and $k$ have the axis up, and $i$ and $j$ have the axis down. So this road needs an experiment that we do not know, and we leave it. If we admit also measurements that are not sharp, a theorem of Busch \cite{Bus} holds in dimension two too, but it assumes a probability for a larger set of questions. Also the collapse of the state after a measurement is not derived.

\section{The turns of the body are not the weak force}
The motions multiply $\psi$ from the left, and they turn the body with respect to the space. The unit quaternions on the right turn the body with respect to its own axes, before the motion. The two actions commute, as for a top, where one can speak of the axes of the laboratory and of the axes of the top. Hence there is a second group $SU(2)$, that the space does not see. It is a natural temptation to say that it is the group of the weak force. In Hestenes \cite{Hes} there is a proposal of this type for the electroweak group. We ask if it agrees with our series.

\begin{prop}[the body frame]\label{prop:body}
\textup{(i)} The linear maps of $\HH$ that commute with all the motions are the multiplications on the right by a quaternion. The ones that commute also with the phase are only the complex multiples of the identity.

\textup{(ii)} The map $\psi\mapsto\psi j$ changes the sign of the phase and turns the axis upside down.

\textup{(iii)} Let the $24$ motions of the tetrahedron act on the plane $W$ of the functions, with zero sum, on the three pairs of opposite edges. Eight motions act as the identity, and among them $-1$. On the spinors, on the left and on the right, $-1$ acts as $-1$.
\end{prop}
\begin{proof}
(i) If $A$ commutes with the motions, then $A(q)=A(q\cdot1)=q\,A(1)$. If it commutes also with the multiplication by $k$ on the right, $A(1)$ commutes with $k$, hence it is $a+bk$. (ii) We have $jk=-kj$, and $gj\,k\,\tilde\jmath\tilde g=-gk\tilde g$. (iii) The pairs of opposite edges are the three axes $\pm i,\pm j,\pm k$, that are preserved by $\pm1,\pm i,\pm j,\pm k$ and permuted in a cycle by the other $16$ motions.
\end{proof}

By (i) and (ii) the second $SU(2)$ does not act on one spinor as an internal symmetry of the usual type. It mixes a state with its opposite, with the phase reversed. To have a doublet that commutes with the phase we must take two spinors, i.e., $8$ real numbers, and introduce an imaginary unit that is not a turn of the body. But for $d=8$, by Theorem \ref{thm:main}, (S) and (I) cannot be both true, and the states are not the positions of a body any more. The body frame gives a doublet at the price of the idea from which we started.

By (iii) there is also a disagreement with the series. In \cite{C30} the weak isospin acts on $W$, and $W$ is made by the edges of the tetrahedron. There a complete turn of the solid does nothing, while in the body frame it changes the sign. Thus they are two different objects, and our results on the group of the three forces \cite{C30,C27} do not use the turns of the body. Moreover a doublet on the right exists for the spinors of both the hands, and the solid does not say why only one of them should feel the force. \emph{We do not identify the body frame with the weak force.} In \cite{C34} the multiplication on the right by a constant quaternion is a symmetry of the free law of motion, and this remains its meaning. It is known with the names of Pauli and G\"ursey, see \cite{Mor}, where it appears exactly as a multiplication on the right.

\section{The states of the tetrahedron}
\subsection{Twenty-four motions, two figures} Until now the motions were continuous. Now we take the $24$ motions of the tetrahedron, i.e., $\pm1,\pm i,\pm j,\pm k$ and $\frac12(\pm1\pm i\pm j\pm k)$, and we ask which states they are. The complex state is the direction of the axis, hence we must choose the axis of the body. A tetrahedron has special axes of two types, i.e., the ones through the middle points of two opposite edges, and the ones through a corner. We recall that a state is a \emph{stabiliser state} if its axis is one of $\pm i,\pm j,\pm k$, and that these are the states that a quantum computer obtains with the operations of the group of Clifford. Bravyi and Kitaev \cite{BK} call \emph{magic} two types of states, that make the computer universal if they are added to these operations. The ones of type $H$ are twelve. The ones of type $T$ are eight, up to the phase, and their axes are the diagonals of the cube, i.e., the directions $\frac1{\sqrt3}(\pm1,\pm1,\pm1)$.

\begin{thm}[octahedron and tetrahedron]\label{thm:24}
Let the $24$ motions of the tetrahedron act on the axis $v$ of a body.
\begin{itemize}
\item[(i)] If $v$ passes through the middle of an edge, the states are the six stabiliser states, i.e., the corners of an octahedron, and each one is reached by four motions, that differ by the phases $1,k,-1,-k$. Two states on different diagonals have $p=\frac12$.
\item[(ii)] If $v$ passes through a corner, the states are four magic states of type $T$, i.e., the corners of a tetrahedron, and each one is reached by six motions, that differ by the six sixth roots of one. Two different states have $p=\frac13$. The opposite axis gives the other four. The group of Clifford contains also quarter turns, that exchange the two sets.
\item[(iii)] For all the other axes there are twelve states, and each one is reached by two motions.
\end{itemize}
\end{thm}
\begin{proof}
The states are the points of the orbit of $v$ under the $12$ rotations of the tetrahedron. The rotations that fix $v$ are $2$ in the first case, $3$ in the second one and $1$ in the third one, and with the sign the motions are the double. The motions that fix the axis are the powers of $k$ in (i), and in (ii) the powers of $\frac12(1+i+j+k)$, whose sixth power is $1$. The angle between two axes is a right angle in (i), and in (ii) $\cos\beta=-\frac13$. We use \eqref{p}.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{.76\textwidth}{!}{\begin{tikzpicture}\shade[ball color=blue!10,opacity=.45] (0.000,0.000) circle(1.750);\draw[gray!60] (0.000,0.000) circle(1.750);\draw[gray!65,line width=.35pt] (-0.712,-0.467)--(-0.570,-0.484);\draw[gray!65,line width=.35pt] (-0.570,-0.484)--(-0.423,-0.496);\draw[gray!65,line width=.35pt] (-0.423,-0.496)--(-0.274,-0.505);\draw[gray!65,line width=.35pt] (-0.274,-0.505)--(-0.122,-0.510);\draw[gray!65,line width=.35pt] (-0.122,-0.510)--(0.031,-0.512);\draw[gray!65,line width=.35pt] (0.031,-0.512)--(0.183,-0.509);\draw[gray!65,line width=.35pt] (0.183,-0.509)--(0.334,-0.502);\draw[gray!65,line width=.35pt] (0.334,-0.502)--(0.482,-0.492);\draw[gray!65,line width=.35pt] (0.482,-0.492)--(0.627,-0.478);\draw[gray!65,line width=.35pt] (0.627,-0.478)--(0.767,-0.460);\draw[gray!65,line width=.35pt] (0.767,-0.460)--(0.901,-0.439);\draw[gray!65,line width=.35pt] (0.901,-0.439)--(1.029,-0.414);\draw[gray!65,line width=.35pt] (1.029,-0.414)--(1.148,-0.386);\draw[gray!65,line width=.35pt] (1.148,-0.386)--(1.259,-0.355);\draw[gray!65,line width=.35pt] (1.259,-0.355)--(1.360,-0.322);\draw[gray!65,line width=.35pt] (1.360,-0.322)--(1.451,-0.286);\draw[gray!65,line width=.35pt] (1.451,-0.286)--(1.531,-0.248);\draw[gray!65,line width=.35pt] (1.531,-0.248)--(1.599,-0.208);\draw[gray!65,line width=.35pt] (1.599,-0.208)--(1.655,-0.167);\draw[gray!65,line width=.35pt] (1.655,-0.167)--(1.698,-0.124);\draw[gray!65,line width=.35pt] (1.698,-0.124)--(1.728,-0.080);\draw[gray!65,line width=.35pt] (1.728,-0.080)--(1.746,-0.036);\draw[gray!65,line width=.35pt] (1.746,-0.036)--(1.750,0.009);\draw[gray!28,line width=.35pt] (1.750,0.009)--(1.740,0.053);\draw[gray!28,line width=.35pt] (1.740,0.053)--(1.718,0.098);\draw[gray!28,line width=.35pt] (1.718,0.098)--(1.682,0.141);\draw[gray!28,line width=.35pt] (1.682,0.141)--(1.634,0.183);\draw[gray!28,line width=.35pt] (1.634,0.183)--(1.573,0.224);\draw[gray!28,line width=.35pt] (1.573,0.224)--(1.500,0.264);\draw[gray!28,line width=.35pt] (1.500,0.264)--(1.416,0.301);\draw[gray!28,line width=.35pt] (1.416,0.301)--(1.321,0.336);\draw[gray!28,line width=.35pt] (1.321,0.336)--(1.216,0.368);\draw[gray!28,line width=.35pt] (1.216,0.368)--(1.101,0.398);\draw[gray!28,line width=.35pt] (1.101,0.398)--(0.979,0.424);\draw[gray!28,line width=.35pt] (0.979,0.424)--(0.848,0.447);\draw[gray!28,line width=.35pt] (0.848,0.447)--(0.712,0.467);\draw[gray!28,line width=.35pt] (0.712,0.467)--(0.570,0.484);\draw[gray!28,line width=.35pt] (0.570,0.484)--(0.423,0.496);\draw[gray!28,line width=.35pt] (0.423,0.496)--(0.274,0.505);\draw[gray!28,line width=.35pt] (0.274,0.505)--(0.122,0.510);\draw[gray!28,line width=.35pt] (0.122,0.510)--(-0.031,0.512);\draw[gray!28,line width=.35pt] (-0.031,0.512)--(-0.183,0.509);\draw[gray!28,line width=.35pt] (-0.183,0.509)--(-0.334,0.502);\draw[gray!28,line width=.35pt] (-0.334,0.502)--(-0.482,0.492);\draw[gray!28,line width=.35pt] (-0.482,0.492)--(-0.627,0.478);\draw[gray!28,line width=.35pt] (-0.627,0.478)--(-0.767,0.460);\draw[gray!28,line width=.35pt] (-0.767,0.460)--(-0.901,0.439);\draw[gray!28,line width=.35pt] (-0.901,0.439)--(-1.029,0.414);\draw[gray!28,line width=.35pt] (-1.029,0.414)--(-1.148,0.386);\draw[gray!28,line width=.35pt] (-1.148,0.386)--(-1.259,0.355);\draw[gray!28,line width=.35pt] (-1.259,0.355)--(-1.360,0.322);\draw[gray!28,line width=.35pt] (-1.360,0.322)--(-1.451,0.286);\draw[gray!28,line width=.35pt] (-1.451,0.286)--(-1.531,0.248);\draw[gray!28,line width=.35pt] (-1.531,0.248)--(-1.599,0.208);\draw[gray!28,line width=.35pt] (-1.599,0.208)--(-1.655,0.167);\draw[gray!28,line width=.35pt] (-1.655,0.167)--(-1.698,0.124);\draw[gray!28,line width=.35pt] (-1.698,0.124)--(-1.728,0.080);\draw[gray!28,line width=.35pt] (-1.728,0.080)--(-1.746,0.036);\draw[gray!28,line width=.35pt] (-1.746,0.036)--(-1.750,-0.009);\draw[gray!65,line width=.35pt] (-1.750,-0.009)--(-1.740,-0.053);\draw[gray!65,line width=.35pt] (-1.740,-0.053)--(-1.718,-0.098);\draw[gray!65,line width=.35pt] (-1.718,-0.098)--(-1.682,-0.141);\draw[gray!65,line width=.35pt] (-1.682,-0.141)--(-1.634,-0.183);\draw[gray!65,line width=.35pt] (-1.634,-0.183)--(-1.573,-0.224);\draw[gray!65,line width=.35pt] (-1.573,-0.224)--(-1.500,-0.264);\draw[gray!65,line width=.35pt] (-1.500,-0.264)--(-1.416,-0.301);\draw[gray!65,line width=.35pt] (-1.416,-0.301)--(-1.321,-0.336);\draw[gray!65,line width=.35pt] (-1.321,-0.336)--(-1.216,-0.368);\draw[gray!65,line width=.35pt] (-1.216,-0.368)--(-1.101,-0.398);\draw[gray!65,line width=.35pt] (-1.101,-0.398)--(-0.979,-0.424);\draw[gray!65,line width=.35pt] (-0.979,-0.424)--(-0.848,-0.447);\draw[gray!65,line width=.35pt] (-0.848,-0.447)--(-0.712,-0.467);\draw[blue!45,line width=.6pt,dashed] (-1.599,0.208)--(0.712,0.467);\draw[blue!45,line width=.6pt,dashed] (0.000,-1.674)--(0.712,0.467);\draw[blue!45,line width=.6pt,dashed] (0.000,-1.674)--(-1.599,0.208);\draw[blue!45,line width=.6pt,dashed] (0.000,1.674)--(0.712,0.467);\draw[blue!45,line width=.6pt,dashed] (1.599,-0.208)--(0.712,0.467);\draw[blue!45,line width=.6pt,dashed] (0.000,1.674)--(-1.599,0.208);\draw[blue!85!black,line width=1.1pt] (0.000,-1.674)--(1.599,-0.208);\draw[blue!85!black,line width=1.1pt] (-1.599,0.208)--(-0.712,-0.467);\draw[blue!85!black,line width=1.1pt] (0.000,-1.674)--(-0.712,-0.467);\draw[blue!85!black,line width=1.1pt] (0.000,1.674)--(1.599,-0.208);\draw[blue!85!black,line width=1.1pt] (0.000,1.674)--(-0.712,-0.467);\draw[blue!85!black,line width=1.1pt] (1.599,-0.208)--(-0.712,-0.467);\shade[ball color=blue] (0.712,0.467) circle(.12);\node[font=\footnotesize] at (0.762,0.787) {$-i$};\shade[ball color=blue] (-1.599,0.208) circle(.12);\node[font=\footnotesize] at (-1.999,0.258) {$-j$};\shade[ball color=blue] (0.000,-1.674) circle(.12);\node[font=\footnotesize] at (0.420,-1.874) {$-k$};\shade[ball color=blue] (0.000,1.674) circle(.12);\node[font=\footnotesize] at (0.000,1.994) {$k$};\shade[ball color=blue] (1.599,-0.208) circle(.12);\node[font=\footnotesize] at (1.929,-0.258) {$j$};\shade[ball color=blue] (-0.712,-0.467) circle(.12);\node[font=\footnotesize] at (-0.982,-0.637) {$i$};\shade[ball color=blue!10,opacity=.45] (6.200,0.000) circle(1.750);\draw[gray!60] (6.200,0.000) circle(1.750);\draw[gray!65,line width=.35pt] (5.488,-0.467)--(5.630,-0.484);\draw[gray!65,line width=.35pt] (5.630,-0.484)--(5.777,-0.496);\draw[gray!65,line width=.35pt] (5.777,-0.496)--(5.926,-0.505);\draw[gray!65,line width=.35pt] (5.926,-0.505)--(6.078,-0.510);\draw[gray!65,line width=.35pt] (6.078,-0.510)--(6.231,-0.512);\draw[gray!65,line width=.35pt] (6.231,-0.512)--(6.383,-0.509);\draw[gray!65,line width=.35pt] (6.383,-0.509)--(6.534,-0.502);\draw[gray!65,line width=.35pt] (6.534,-0.502)--(6.682,-0.492);\draw[gray!65,line width=.35pt] (6.682,-0.492)--(6.827,-0.478);\draw[gray!65,line width=.35pt] (6.827,-0.478)--(6.967,-0.460);\draw[gray!65,line width=.35pt] (6.967,-0.460)--(7.101,-0.439);\draw[gray!65,line width=.35pt] (7.101,-0.439)--(7.229,-0.414);\draw[gray!65,line width=.35pt] (7.229,-0.414)--(7.348,-0.386);\draw[gray!65,line width=.35pt] (7.348,-0.386)--(7.459,-0.355);\draw[gray!65,line width=.35pt] (7.459,-0.355)--(7.560,-0.322);\draw[gray!65,line width=.35pt] (7.560,-0.322)--(7.651,-0.286);\draw[gray!65,line width=.35pt] (7.651,-0.286)--(7.731,-0.248);\draw[gray!65,line width=.35pt] (7.731,-0.248)--(7.799,-0.208);\draw[gray!65,line width=.35pt] (7.799,-0.208)--(7.855,-0.167);\draw[gray!65,line width=.35pt] (7.855,-0.167)--(7.898,-0.124);\draw[gray!65,line width=.35pt] (7.898,-0.124)--(7.928,-0.080);\draw[gray!65,line width=.35pt] (7.928,-0.080)--(7.946,-0.036);\draw[gray!65,line width=.35pt] (7.946,-0.036)--(7.950,0.009);\draw[gray!28,line width=.35pt] (7.950,0.009)--(7.940,0.053);\draw[gray!28,line width=.35pt] (7.940,0.053)--(7.918,0.098);\draw[gray!28,line width=.35pt] (7.918,0.098)--(7.882,0.141);\draw[gray!28,line width=.35pt] (7.882,0.141)--(7.834,0.183);\draw[gray!28,line width=.35pt] (7.834,0.183)--(7.773,0.224);\draw[gray!28,line width=.35pt] (7.773,0.224)--(7.700,0.264);\draw[gray!28,line width=.35pt] (7.700,0.264)--(7.616,0.301);\draw[gray!28,line width=.35pt] (7.616,0.301)--(7.521,0.336);\draw[gray!28,line width=.35pt] (7.521,0.336)--(7.416,0.368);\draw[gray!28,line width=.35pt] (7.416,0.368)--(7.301,0.398);\draw[gray!28,line width=.35pt] (7.301,0.398)--(7.179,0.424);\draw[gray!28,line width=.35pt] (7.179,0.424)--(7.048,0.447);\draw[gray!28,line width=.35pt] (7.048,0.447)--(6.912,0.467);\draw[gray!28,line width=.35pt] (6.912,0.467)--(6.770,0.484);\draw[gray!28,line width=.35pt] (6.770,0.484)--(6.623,0.496);\draw[gray!28,line width=.35pt] (6.623,0.496)--(6.474,0.505);\draw[gray!28,line width=.35pt] (6.474,0.505)--(6.322,0.510);\draw[gray!28,line width=.35pt] (6.322,0.510)--(6.169,0.512);\draw[gray!28,line width=.35pt] (6.169,0.512)--(6.017,0.509);\draw[gray!28,line width=.35pt] (6.017,0.509)--(5.866,0.502);\draw[gray!28,line width=.35pt] (5.866,0.502)--(5.718,0.492);\draw[gray!28,line width=.35pt] (5.718,0.492)--(5.573,0.478);\draw[gray!28,line width=.35pt] (5.573,0.478)--(5.433,0.460);\draw[gray!28,line width=.35pt] (5.433,0.460)--(5.299,0.439);\draw[gray!28,line width=.35pt] (5.299,0.439)--(5.171,0.414);\draw[gray!28,line width=.35pt] (5.171,0.414)--(5.052,0.386);\draw[gray!28,line width=.35pt] (5.052,0.386)--(4.941,0.355);\draw[gray!28,line width=.35pt] (4.941,0.355)--(4.840,0.322);\draw[gray!28,line width=.35pt] (4.840,0.322)--(4.749,0.286);\draw[gray!28,line width=.35pt] (4.749,0.286)--(4.669,0.248);\draw[gray!28,line width=.35pt] (4.669,0.248)--(4.601,0.208);\draw[gray!28,line width=.35pt] (4.601,0.208)--(4.545,0.167);\draw[gray!28,line width=.35pt] (4.545,0.167)--(4.502,0.124);\draw[gray!28,line width=.35pt] (4.502,0.124)--(4.472,0.080);\draw[gray!28,line width=.35pt] (4.472,0.080)--(4.454,0.036);\draw[gray!28,line width=.35pt] (4.454,0.036)--(4.450,-0.009);\draw[gray!65,line width=.35pt] (4.450,-0.009)--(4.460,-0.053);\draw[gray!65,line width=.35pt] (4.460,-0.053)--(4.482,-0.098);\draw[gray!65,line width=.35pt] (4.482,-0.098)--(4.518,-0.141);\draw[gray!65,line width=.35pt] (4.518,-0.141)--(4.566,-0.183);\draw[gray!65,line width=.35pt] (4.566,-0.183)--(4.627,-0.224);\draw[gray!65,line width=.35pt] (4.627,-0.224)--(4.700,-0.264);\draw[gray!65,line width=.35pt] (4.700,-0.264)--(4.784,-0.301);\draw[gray!65,line width=.35pt] (4.784,-0.301)--(4.879,-0.336);\draw[gray!65,line width=.35pt] (4.879,-0.336)--(4.984,-0.368);\draw[gray!65,line width=.35pt] (4.984,-0.368)--(5.099,-0.398);\draw[gray!65,line width=.35pt] (5.099,-0.398)--(5.221,-0.424);\draw[gray!65,line width=.35pt] (5.221,-0.424)--(5.352,-0.447);\draw[gray!65,line width=.35pt] (5.352,-0.447)--(5.488,-0.467);\draw[red!45,line width=.6pt,dashed] (5.688,1.356)--(7.534,-0.817);\draw[red!45,line width=.6pt,dashed] (5.688,1.356)--(4.866,-1.116);\draw[red!45,line width=.6pt,dashed] (7.534,-0.817)--(4.866,-1.116);\draw[red!85!black,line width=1.1pt] (5.688,1.356)--(6.712,0.576);\draw[red!85!black,line width=1.1pt] (7.534,-0.817)--(6.712,0.576);\draw[red!85!black,line width=1.1pt] (4.866,-1.116)--(6.712,0.576);\shade[ball color=red] (5.688,1.356) circle(.12);\shade[ball color=red] (7.534,-0.817) circle(.12);\shade[ball color=red] (4.866,-1.116) circle(.12);\shade[ball color=red] (6.712,0.576) circle(.12);\node[align=center,font=\footnotesize] at (0,-2.6) {axis at the middle of an edge\\$24=6\times4$};\node[align=center,font=\footnotesize] at (6.2,-2.6) {axis at a corner\\$24=4\times6$};\end{tikzpicture}}
\caption{\emph{The same $24$ motions, seen as states of a spin. Left: the axis of the body is at the middle of an edge, and we see the six stabiliser states, i.e., three bases. Right: the axis is at a corner, and we see four magic states.}}\label{fig:bloch}
\end{figure}

We find it a beautiful fact (Fig.~\ref{fig:bloch}). The octahedron on the left is made by three bases such that a state of one of them says nothing on the others, and the tetrahedron on the right is the most symmetric set of four states of a spin. Both the figures are well known in quantum information, with the names of mutually unbiased bases and SIC, and the relation between them is studied, e.g., in \cite{Ben}. Here they are the same $24$ motions, i.e., $6\times4$ and $4\times6$, and only the axis is different. The numbers of the phases are the fourth and the sixth roots of one.

We must not read too much in this. The half turns $\pm i,\pm j,\pm k$, that in \cite{C38} are the six doors of the space, are \emph{not} the six states of the octahedron. With the axis $k$ they give only the two states $\pm k$, because a half turn sends each of the three axes into itself. A place and a state are written with the same quaternion, but they are read in different ways.

\subsection{The states on the points of the crystal} The sums of the $24$ motions are the points of the crystal. By (S) each point $x\neq0$ is a state too, with the axis $r=xk\tilde x/|x|^2$. Which states do we find?

\begin{thm}[sums of two squares]\label{thm:sq}
Let the axis of the body be $k$.
\begin{itemize}
\item[(i)] The axes of the states on the points of the crystal are all the directions with rational components, and only them.
\item[(ii)] Let $p=\frac mn$, in lowest terms, be the number $p_\CC$ of two of these states. Then $m$ and $n-m$ are both sums of two squares of integers. Conversely, each number of this type is found.
\item[(iii)] In particular $n$ is never a multiple of four. The values $p=\frac14$ and $p=\frac34$, i.e., the angles of $120$ and $60$ degrees between the axes, never appear.
\end{itemize}
\end{thm}
\begin{proof}
(i) The components of $r$ are rational. Conversely let $r$ be a rational direction, and $q=1-rk$. Since $r^2=k^2=-1$, we have $rq=r+k=qk$. If $r\neq-k$ then $q\neq0$ and $r=qkq^{-1}$, and a multiple of $q$ has integer components. If $r=-k$ we take $q=i$.

(ii) The number $p$ of $x$ and $y$ is the one of $1$ and $\tilde xy$, that is a point of the crystal. We can multiply it by two, and we write it as $a+ib$, where $a=a_1+a_2k$ and $b=b_1+b_2k$ have integer components. Then $p=A/(A+B)$, with $A=a_1^2+a_2^2$ and $B=b_1^2+b_2^2$. If $p\neq0,1$, then $p(1-p)=AB/(A+B)^2$, and $AB$ is a sum of two squares. Hence $m(n-m)$ is a sum of two squares of rational numbers. By a theorem of Fermat and Euler this happens if and only if the primes of the form $4h+3$ have even exponents in it. But $m$ and $n-m$ have no common factor, hence the same is true for each of them. The cases $p=0,1$ are immediate. Conversely, if $m=a_1^2+a_2^2$ and $n-m=b_1^2+b_2^2$ we take the state $a+ib$.

(iii) If $4$ divides $n$, then $m$ and $n-m$ are odd. An odd sum of two squares is $1$ more than a multiple of four, hence $n$ would be $2$ more than a multiple of four.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{.86\textwidth}{!}{\begin{tikzpicture}[x=.47cm,y=2.5cm]\fill[red!9] (3.50,-.04) rectangle (4.50,1.04);\fill[red!9] (7.50,-.04) rectangle (8.50,1.04);\fill[red!9] (11.50,-.04) rectangle (12.50,1.04);\fill[red!9] (15.50,-.04) rectangle (16.50,1.04);\fill[red!9] (19.50,-.04) rectangle (20.50,1.04);\fill[red!9] (23.50,-.04) rectangle (24.50,1.04);\shade[ball color=blue] (1,0.0000) circle(2.1pt);\shade[ball color=blue] (1,1.0000) circle(2.1pt);\node[font=\scriptsize] at (1,-.13) {$1$};\shade[ball color=blue] (2,0.5000) circle(2.1pt);\node[font=\scriptsize] at (2,-.13) {$2$};\shade[ball color=blue] (3,0.3333) circle(2.1pt);\shade[ball color=blue] (3,0.6667) circle(2.1pt);\node[font=\scriptsize] at (3,-.13) {$3$};\draw[gray!55,line width=.35pt] (4,0.2500) circle(1.2pt);\draw[gray!55,line width=.35pt] (4,0.7500) circle(1.2pt);\node[font=\scriptsize] at (4,-.13) {$4$};\shade[ball color=blue] (5,0.2000) circle(2.1pt);\draw[gray!55,line width=.35pt] (5,0.4000) circle(1.2pt);\draw[gray!55,line width=.35pt] (5,0.6000) circle(1.2pt);\shade[ball color=blue] (5,0.8000) circle(2.1pt);\node[font=\scriptsize] at (5,-.13) {$5$};\shade[ball color=blue] (6,0.1667) circle(2.1pt);\shade[ball color=blue] (6,0.8333) circle(2.1pt);\node[font=\scriptsize] at (6,-.13) {$6$};\draw[gray!55,line width=.35pt] (7,0.1429) circle(1.2pt);\shade[ball color=blue] (7,0.2857) circle(2.1pt);\draw[gray!55,line width=.35pt] (7,0.4286) circle(1.2pt);\draw[gray!55,line width=.35pt] (7,0.5714) circle(1.2pt);\shade[ball color=blue] (7,0.7143) circle(2.1pt);\draw[gray!55,line width=.35pt] (7,0.8571) circle(1.2pt);\node[font=\scriptsize] at (7,-.13) {$7$};\draw[gray!55,line width=.35pt] (8,0.1250) circle(1.2pt);\draw[gray!55,line width=.35pt] (8,0.3750) circle(1.2pt);\draw[gray!55,line width=.35pt] (8,0.6250) circle(1.2pt);\draw[gray!55,line width=.35pt] (8,0.8750) circle(1.2pt);\node[font=\scriptsize] at (8,-.13) {$8$};\shade[ball color=blue] (9,0.1111) circle(2.1pt);\draw[gray!55,line width=.35pt] (9,0.2222) circle(1.2pt);\shade[ball color=blue] (9,0.4444) circle(2.1pt);\shade[ball color=blue] (9,0.5556) circle(2.1pt);\draw[gray!55,line width=.35pt] (9,0.7778) circle(1.2pt);\shade[ball color=blue] (9,0.8889) circle(2.1pt);\node[font=\scriptsize] at (9,-.13) {$9$};\shade[ball color=blue] (10,0.1000) circle(2.1pt);\draw[gray!55,line width=.35pt] (10,0.3000) circle(1.2pt);\draw[gray!55,line width=.35pt] (10,0.7000) circle(1.2pt);\shade[ball color=blue] (10,0.9000) circle(2.1pt);\node[font=\scriptsize] at (10,-.13) {$10$};\shade[ball color=blue] (11,0.0909) circle(2.1pt);\shade[ball color=blue] (11,0.1818) circle(2.1pt);\draw[gray!55,line width=.35pt] (11,0.2727) circle(1.2pt);\draw[gray!55,line width=.35pt] (11,0.3636) circle(1.2pt);\draw[gray!55,line width=.35pt] (11,0.4545) circle(1.2pt);\draw[gray!55,line width=.35pt] (11,0.5455) circle(1.2pt);\draw[gray!55,line width=.35pt] (11,0.6364) circle(1.2pt);\draw[gray!55,line width=.35pt] (11,0.7273) circle(1.2pt);\shade[ball color=blue] (11,0.8182) circle(2.1pt);\shade[ball color=blue] (11,0.9091) circle(2.1pt);\node[font=\scriptsize] at (11,-.13) {$11$};\draw[gray!55,line width=.35pt] (12,0.0833) circle(1.2pt);\draw[gray!55,line width=.35pt] (12,0.4167) circle(1.2pt);\draw[gray!55,line width=.35pt] (12,0.5833) circle(1.2pt);\draw[gray!55,line width=.35pt] (12,0.9167) circle(1.2pt);\node[font=\scriptsize] at (12,-.13) {$12$};\draw[gray!55,line width=.35pt] (13,0.0769) circle(1.2pt);\draw[gray!55,line width=.35pt] (13,0.1538) circle(1.2pt);\draw[gray!55,line width=.35pt] (13,0.2308) circle(1.2pt);\shade[ball color=blue] (13,0.3077) circle(2.1pt);\shade[ball color=blue] (13,0.3846) circle(2.1pt);\draw[gray!55,line width=.35pt] (13,0.4615) circle(1.2pt);\draw[gray!55,line width=.35pt] (13,0.5385) circle(1.2pt);\shade[ball color=blue] (13,0.6154) circle(2.1pt);\shade[ball color=blue] (13,0.6923) circle(2.1pt);\draw[gray!55,line width=.35pt] (13,0.7692) circle(1.2pt);\draw[gray!55,line width=.35pt] (13,0.8462) circle(1.2pt);\draw[gray!55,line width=.35pt] (13,0.9231) circle(1.2pt);\node[font=\scriptsize] at (13,-.13) {$13$};\shade[ball color=blue] (14,0.0714) circle(2.1pt);\draw[gray!55,line width=.35pt] (14,0.2143) circle(1.2pt);\shade[ball color=blue] (14,0.3571) circle(2.1pt);\shade[ball color=blue] (14,0.6429) circle(2.1pt);\draw[gray!55,line width=.35pt] (14,0.7857) circle(1.2pt);\shade[ball color=blue] (14,0.9286) circle(2.1pt);\node[font=\scriptsize] at (14,-.13) {$14$};\draw[gray!55,line width=.35pt] (15,0.0667) circle(1.2pt);\shade[ball color=blue] (15,0.1333) circle(2.1pt);\draw[gray!55,line width=.35pt] (15,0.2667) circle(1.2pt);\draw[gray!55,line width=.35pt] (15,0.4667) circle(1.2pt);\draw[gray!55,line width=.35pt] (15,0.5333) circle(1.2pt);\draw[gray!55,line width=.35pt] (15,0.7333) circle(1.2pt);\shade[ball color=blue] (15,0.8667) circle(2.1pt);\draw[gray!55,line width=.35pt] (15,0.9333) circle(1.2pt);\node[font=\scriptsize] at (15,-.13) {$15$};\draw[gray!55,line width=.35pt] (16,0.0625) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.1875) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.3125) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.4375) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.5625) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.6875) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.8125) circle(1.2pt);\draw[gray!55,line width=.35pt] (16,0.9375) circle(1.2pt);\node[font=\scriptsize] at (16,-.13) {$16$};\shade[ball color=blue] (17,0.0588) circle(2.1pt);\draw[gray!55,line width=.35pt] (17,0.1176) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.1765) circle(1.2pt);\shade[ball color=blue] (17,0.2353) circle(2.1pt);\draw[gray!55,line width=.35pt] (17,0.2941) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.3529) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.4118) circle(1.2pt);\shade[ball color=blue] (17,0.4706) circle(2.1pt);\shade[ball color=blue] (17,0.5294) circle(2.1pt);\draw[gray!55,line width=.35pt] (17,0.5882) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.6471) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.7059) circle(1.2pt);\shade[ball color=blue] (17,0.7647) circle(2.1pt);\draw[gray!55,line width=.35pt] (17,0.8235) circle(1.2pt);\draw[gray!55,line width=.35pt] (17,0.8824) circle(1.2pt);\shade[ball color=blue] (17,0.9412) circle(2.1pt);\node[font=\scriptsize] at (17,-.13) {$17$};\shade[ball color=blue] (18,0.0556) circle(2.1pt);\shade[ball color=blue] (18,0.2778) circle(2.1pt);\draw[gray!55,line width=.35pt] (18,0.3889) circle(1.2pt);\draw[gray!55,line width=.35pt] (18,0.6111) circle(1.2pt);\shade[ball color=blue] (18,0.7222) circle(2.1pt);\shade[ball color=blue] (18,0.9444) circle(2.1pt);\node[font=\scriptsize] at (18,-.13) {$18$};\shade[ball color=blue] (19,0.0526) circle(2.1pt);\shade[ball color=blue] (19,0.1053) circle(2.1pt);\draw[gray!55,line width=.35pt] (19,0.1579) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.2105) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.2632) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.3158) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.3684) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.4211) circle(1.2pt);\shade[ball color=blue] (19,0.4737) circle(2.1pt);\shade[ball color=blue] (19,0.5263) circle(2.1pt);\draw[gray!55,line width=.35pt] (19,0.5789) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.6316) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.6842) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.7368) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.7895) circle(1.2pt);\draw[gray!55,line width=.35pt] (19,0.8421) circle(1.2pt);\shade[ball color=blue] (19,0.8947) circle(2.1pt);\shade[ball color=blue] (19,0.9474) circle(2.1pt);\node[font=\scriptsize] at (19,-.13) {$19$};\draw[gray!55,line width=.35pt] (20,0.0500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.1500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.3500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.4500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.5500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.6500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.8500) circle(1.2pt);\draw[gray!55,line width=.35pt] (20,0.9500) circle(1.2pt);\node[font=\scriptsize] at (20,-.13) {$20$};\shade[ball color=blue] (21,0.0476) circle(2.1pt);\draw[gray!55,line width=.35pt] (21,0.0952) circle(1.2pt);\shade[ball color=blue] (21,0.1905) circle(2.1pt);\shade[ball color=blue] (21,0.2381) circle(2.1pt);\shade[ball color=blue] (21,0.3810) circle(2.1pt);\draw[gray!55,line width=.35pt] (21,0.4762) circle(1.2pt);\draw[gray!55,line width=.35pt] (21,0.5238) circle(1.2pt);\shade[ball color=blue] (21,0.6190) circle(2.1pt);\shade[ball color=blue] (21,0.7619) circle(2.1pt);\shade[ball color=blue] (21,0.8095) circle(2.1pt);\draw[gray!55,line width=.35pt] (21,0.9048) circle(1.2pt);\shade[ball color=blue] (21,0.9524) circle(2.1pt);\node[font=\scriptsize] at (21,-.13) {$21$};\draw[gray!55,line width=.35pt] (22,0.0455) circle(1.2pt);\draw[gray!55,line width=.35pt] (22,0.1364) circle(1.2pt);\shade[ball color=blue] (22,0.2273) circle(2.1pt);\draw[gray!55,line width=.35pt] (22,0.3182) circle(1.2pt);\shade[ball color=blue] (22,0.4091) circle(2.1pt);\shade[ball color=blue] (22,0.5909) circle(2.1pt);\draw[gray!55,line width=.35pt] (22,0.6818) circle(1.2pt);\shade[ball color=blue] (22,0.7727) circle(2.1pt);\draw[gray!55,line width=.35pt] (22,0.8636) circle(1.2pt);\draw[gray!55,line width=.35pt] (22,0.9545) circle(1.2pt);\node[font=\scriptsize] at (22,-.13) {$22$};\draw[gray!55,line width=.35pt] (23,0.0435) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.0870) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.1304) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.1739) circle(1.2pt);\shade[ball color=blue] (23,0.2174) circle(2.1pt);\draw[gray!55,line width=.35pt] (23,0.2609) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.3043) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.3478) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.3913) circle(1.2pt);\shade[ball color=blue] (23,0.4348) circle(2.1pt);\draw[gray!55,line width=.35pt] (23,0.4783) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.5217) circle(1.2pt);\shade[ball color=blue] (23,0.5652) circle(2.1pt);\draw[gray!55,line width=.35pt] (23,0.6087) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.6522) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.6957) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.7391) circle(1.2pt);\shade[ball color=blue] (23,0.7826) circle(2.1pt);\draw[gray!55,line width=.35pt] (23,0.8261) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.8696) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.9130) circle(1.2pt);\draw[gray!55,line width=.35pt] (23,0.9565) circle(1.2pt);\node[font=\scriptsize] at (23,-.13) {$23$};\draw[gray!55,line width=.35pt] (24,0.0417) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.2083) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.2917) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.4583) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.5417) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.7083) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.7917) circle(1.2pt);\draw[gray!55,line width=.35pt] (24,0.9583) circle(1.2pt);\node[font=\scriptsize] at (24,-.13) {$24$};\draw[->] (.2,-.04)--(.2,1.12);\node[left,font=\scriptsize] at (.2,0) {$0$};\node[left,font=\scriptsize] at (.2,.5) {$\frac12$};\node[left,font=\scriptsize] at (.2,1) {$1$};\node[font=\footnotesize] at (12.5,-.27) {denominator $n$};\end{tikzpicture}}
\caption{\emph{The numbers $p=\frac mn$ in lowest terms, with $n\leq24$. The blue ones are found between two states of the crystal, and the empty ones never. In the red columns, where $n$ is a multiple of four, there is nothing.}}\label{fig:sq}
\end{figure}

In Fig.~\ref{fig:sq} we see the pattern. With the axis at a corner the pattern is different. We have $x=a+b\,(i-j)$, where $a,b$ are complex numbers made with $1$ and $i+j+k$ and with rational coefficients, and $|i-j|^2=2$. Hence $\frac p{1-p}=\frac{|a|^2}{2|b|^2}$. The numbers $|a|^2$ and $|b|^2$ have the form $x^2+3y^2$, where the prime $2$ has always an even exponent. Therefore, for $p\neq0,1$, one of the numbers $m$ and $n-m$ is even, the other one is odd, and \emph{$n$ is always odd}. For instance $\frac13$ appears and $\frac12$ does not. The list of the angles depends on the axis.

Is this a prediction? \emph{We think that it is not.} The rational directions are dense on the sphere, and each experiment has an error, hence no measurement can distinguish these states from all the others. Moreover, in our series the \emph{places} are on the crystal, while the field in a place has complex values that are not restricted. That also the states are on the crystal would be a new hypothesis. A theory of the quantum states with rational numbers was proposed by Palmer \cite{Pal}, with different rules, and approximations of the rotations by integer quaternions are a practical tool for the quantum computers \cite{BGS}.

\section{Where the idea stops}
\subsection{Two particles} The superposition principle holds also for two particles, or for a particle with more states. Is each state of two particles a pair of moved bodies?

\begin{prop}[two particles]\label{prop:two}
\textup{(i)} There is no closed group of motions, connected or not, for which the states of a system with $d>4$ satisfy \textup{(S)} and \textup{(I)}.

\textup{(ii)} Let two particles with spin $\frac12$ be moved separately, and let also the phase be a motion. For any reference state in $\CC^2\otimes\CC^2$, the moved states are not closed under the sum.
\end{prop}
\begin{proof}
(i) If the group is connected, this is Theorem \ref{thm:main}. If it is not, it has a finite number of parts, and the sphere is a finite union of closed orbits of the part that contains $1$, all of the same dimension. Then they are open, and since the sphere is connected there is only one. Hence this part satisfies (S) and (I) alone. (ii) We write a state as a complex matrix $M$ with two rows and two columns. The motions send $M$ to $e^{i\alpha}g\,M\,h^{t}$, hence the ratio between $|\det M|$ and $|M|^2$ is the same for all the moved states. The sums of moved states are a complex space that is preserved by all the pairs $g,h$, and it is well known that such a space is zero or everything. But in $\CC^2\otimes\CC^2$ the ratio is not constant. It is zero for ``up, up'', and it is not zero for the sum of ``up, up'' and ``down, down''.
\end{proof}

Therefore \emph{the entanglement is not a consequence of our requests}. The superposition of two particles must be assumed again. The tensor product must be added too, or it can be derived from the request that all the particles have one phase \cite{C40}. There is a real version, i.e., $\HH\otimes_\RR\HH$ has dimension $16$ and it is the space of the real matrices $4\times4$, but also there not all the states are moved bodies. We consider this the strongest objection to the idea. If ``each state is a moved body'' were a law of nature, it would hold for all the systems. Instead it holds only for the smallest one.

\subsection{Places and states} There is a second gap, and it is more important for the series. In \cite{C38,C34} the sums of the motions are the \emph{places} of the world, and the field in each place is another object. The theorem of this work says why the \emph{states} of a body can be added. To obtain the crystal of the places we need a bridge, i.e.,
\begin{equation}\label{bridge} \emph{a place is a state of the smallest spin.} \end{equation}
This is an hypothesis, and without it the theorem says nothing on the crystal. It asks more than it seems. In the quantum theory a state multiplied by a number is the same state, while $x$ and $2x$ are two different places, and also $x$ and $-x$. For instance, by Theorem \ref{thm:24} the $24$ neighbours of the origin, with the axis $k$, would be only six states. Thus a place would be a state with its size, its phase and its sign. No measurement on a single particle shows them, and the neutrons show the sign only as a comparison between two parts of a wave. In the theory of von Weizs\"acker \cite{Lyr} there is an hypothesis of the same spirit, with the sphere $S^3$ and without the size. In favour of \eqref{bridge} there is only the simplicity, because then (S), (I) and the other hypotheses of Cor.~\ref{cor:body} give the crystal of \cite{C38}. Against it there is the usual quantum mechanics, where a place is something that we measure, and two places are added only as positions of a vector. We cannot decide.

\section{The accounts}
The accounts are in Table \ref{tab:acc}. If we compare with \cite{C38}, the number of the assumptions has not decreased. The sentence ``motions can be added'' became ``states can be added, and each state shows its motion''. We think that this is progress, because the first half is a principle that each laboratory confirms, and the second half is at least a clear picture.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lp{.8\textwidth}@{}}
\toprule
proved & \textbf{(S) and (I) give the circle or the rotations of three dimensions with sign}, and the sum of two motions is a motion (Thm.~\ref{thm:main}); with a crystal and without a preferred line, the tetrahedron (Cor.~\ref{cor:body}); the phase is necessary (Prop.~\ref{prop:pha}); the $24$ motions are the six stabiliser states or four magic states (Thm.~\ref{thm:24}); the values $p$ on the crystal (Thm.~\ref{thm:sq})\\\addlinespace
known & the spheres that are groups \cite{Sam}, the groups that act transitively on spheres \cite{MS,Bor}, and in exactly one way on the vectors \cite{Kal}; three dimensions from the simplest alternative \cite{Lyr}; the spinor as a rotation \cite{Hes}; the spin one half is quaternionic \cite{Bae}; the magic states \cite{BK}\\\addlinespace
assumed & states are vectors, and motions respect sums and lengths; the superposition principle; each state is a moved body, and no continuous motion is invisible; the motions do not all commute; \eqref{bridge}\\\addlinespace
compatible & the rule of Born; the complex numbers, if we choose an axis in the body\\\addlinespace
false & that (S) alone, or (I) alone, gives three dimensions; that the turns of the body are the isospin of the series; that the idea holds for two particles; that the six doors are the six stabiliser states\\\addlinespace
open & why (I); the measurement; why complex numbers and the tensor product, that in \cite{C40} follow from one phase for all the bodies; why a place should be a state, with its size, phase and sign\\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{\emph{The accounts of this work.}}\label{tab:acc}
\end{table}

\section{Conclusions and future developments}
We asked why motions should be added. We found that an electron does it, i.e., the sum of two of its states is the state of an electron that has been moved in a third way. If we take this as a property of the smallest things, and no motion is hidden, then we do not need to know in advance what the motions are. Two independent turns give a third one, for a fourth there is no place, and the space of the turns has three dimensions.

A chair cannot be in the sum of two positions, and an electron can. We find it remarkable that the electron can do it in such a simple way only because the space has three dimensions, or, if one prefers to read the theorem from the other side, that the space has three dimensions because the smallest thing can do it. The theorem does not say which is the cause.

We leave some problems for future works. The first one is the pair, i.e., if there is a weaker form of (I) that holds also for two particles, and that still selects the number three. The second one is the bridge \eqref{bridge} between places and states. The third one is the axis. We have seen that the choice between the edge and the corner exchanges the octahedron and the tetrahedron, and it would be definitely interesting to understand if the crystal prefers one of them.

\subsection*{Reproducibility} The orbits of Table \ref{tab:gr}, the formulas \eqref{p}, the maps of Prop.~\ref{prop:body}, the $24$ states with their numbers $p$, and the values of $p$ on more than ten thousand points of the crystal, with the axis at an edge and at a corner, were computed with the script \texttt{why\_v2.py}.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}